\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Commutative Rings, Ideals, Quotient Rings, Isomorphism Theorems, and the Euclidean--PID--UFD Hierarchy in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{RingTheory.lean}, namespace \texttt{RingTheory}) covering the foundational theory of commutative unital rings, ideals, quotient rings, and unique factorization. Working from scratch with zero Mathlib or external imports, we machine-check: (i) commutative rings, integral domains, fields (with a proof that every field is an integral domain), subrings, ideals (bottom, top, sum, principal, prime, and maximal ideals), ring homomorphisms (with kernel as an ideal, image as a subring, and injectivity characterization), and ring isomorphisms; (ii) quotient rings constructed directly via Lean's \texttt{Quotient} type modulo $a - b \in I$, their verified \texttt{CommRing} instance, universal property, the First, Second, and Third Ring Isomorphism Theorems, and the order-preserving Correspondence Theorem preserving primality and maximality; (iii) the quotient characterizations showing that $R/I$ is an integral domain if and only if $I$ is prime and $R/I$ is a field if and only if $I$ is maximal, yielding both direct and quotient-based proofs that every maximal ideal is prime; and (iv) the Euclidean Domain $\Rightarrow$ PID $\Rightarrow$ UFD hierarchy, including irreducibility-primality equivalence and the ascending chain condition on ideals (ACCP) in PIDs, existence and uniqueness of irreducible factorizations up to associates and permutation, and a concrete instantiation for $\mathbb{Z}$. All 21 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with several core theorems avoiding choice or quotient soundness altogether).
\end{abstract}


\section{Introduction}
Commutative ring theory provides the structural backbone of modern algebra, algebraic geometry, and algebraic number theory \cite{atiyah1969,dummit2004,lang2002}. Two pillars anchor an introductory graduate treatment: the quotient-and-ideal calculus (the three Ring Isomorphism Theorems, the Correspondence Theorem, and the characterization of prime and maximal ideals through quotients) and the divisibility hierarchy linking Euclidean domains, principal ideal domains (PIDs), and unique factorization domains (UFDs).

This paper documents a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{RingTheory.lean}, namespace \texttt{RingTheory}, 1{,}677 lines). It uses no Mathlib or third-party packages and verifies every statement directly in the Lean~4.37.1 kernel. The verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Algebraic Structures, Ideals, and Homomorphisms}

All algebraic structures are polymorphic over a universe \texttt{u} (and \texttt{v}, \texttt{w} for morphisms).

\begin{definition}[Commutative Rings, Integral Domains, and Fields]
\leavevmode
\begin{itemize}
\item A \emph{commutative ring} (\texttt{CommRing R}) supplies constants $0, 1 : R$, binary operations $+, \cdot : R \to R \to R$, and unary negation $- : R \to R$ satisfying the usual associative, commutative, identity, inverse, and left-distributive axioms. Subtraction is defined as $a - b := a + (-b)$ (\texttt{CommRing.sub}). Standard derived identities---right distributivity, cancellation, $0 \cdot a = 0$, $(-a)b = -(ab)$, and $(ab - cd) = (a-c)b + c(b-d)$---are established directly from the axioms.
\item An \emph{integral domain} (\texttt{IntegralDomain R}) extends \texttt{CommRing R} with $0 \neq 1$ and absence of zero divisors ($ab = 0 \implies a = 0 \lor b = 0$). Multiplicative cancellation of nonzero elements (\texttt{mul\_left\_cancel\_of\_ne\_zero}, \texttt{mul\_right\_cancel\_of\_ne\_zero}) follows immediately.
\item A \emph{field} (\texttt{Field R}) extends \texttt{CommRing R} with $0 \neq 1$ and an inverse map $\mathrm{inv} : R \to R$ satisfying $a \cdot \mathrm{inv}(a) = 1$ for all $a \neq 0$.
\end{itemize}
\end{definition}

Every field yields an integral domain (\texttt{field\_is\_integralDomain}): if $ab = 0$ and $a \neq 0$, multiplying on the left by $\mathrm{inv}(a)$ forces $b = 0$.

For fixed \texttt{CommRing R}, we define Prop-valued predicates for the domain and field properties (\texttt{IsIntegralDomain R} and \texttt{IsField R}) so that statements about a fixed ring instance such as $R/I$ avoid typeclass diamond issues. We prove \texttt{isField\_imp\_isIntegralDomain} and provide a noncomputable upgrade \texttt{IsField.toField}.

\begin{definition}[Subrings, Ideals, and Ring Morphisms]
\leavevmode
\begin{itemize}
\item A \emph{subring} $S$ (\texttt{Subring R}) is a predicate closed under $0, 1, +, -, \cdot$. Its subtype $\{x : R \mid x \in S\}$ inherits a \texttt{CommRing} instance (\texttt{Subring.instCommRingSubtype}).
\item An \emph{ideal} $I$ (\texttt{Ideal R}) is a predicate closed under $0, +, -$ and left multiplication by all $r \in R$ (hence also right multiplication by commutativity). We construct the zero ideal $\bot$ (\texttt{Ideal.bot}), the unit ideal $\top$ (\texttt{Ideal.top}), ideal sums $I + J$ (\texttt{Ideal.sup}), and principal ideals $(a) = \{ra : r \in R\}$ (\texttt{Ideal.principal}). Ideals are ordered by inclusion $I \le J$, and $I = \top \iff 1 \in I$ (\texttt{eq\_top\_iff\_one\_mem}).
\item An ideal $I$ is \emph{principal} (\texttt{IsPrincipal}) if $I = (a)$ for some $a \in R$; \emph{prime} (\texttt{IsPrime}) if $I \neq \top$ and $ab \in I \implies a \in I \lor b \in I$; and \emph{maximal} (\texttt{IsMaximal}) if $I \neq \top$ and every ideal $J \ge I$ satisfies $J = I$ or $J = \top$.
\item A \emph{ring homomorphism} $f : R \to S$ (\texttt{RingHom R S}) preserves $1, +, \cdot$ (and hence $0, -, \mathrm{sub}$). Its kernel $\ker(f) = \{x : f(x) = 0\}$ is an ideal (\texttt{RingHom.ker}), its image $\mathrm{im}(f)$ is a subring (\texttt{RingHom.im}), and $\ker(f) = \bot \iff f$ is injective (\texttt{RingHom.ker\_eq\_bot\_iff\_injective}).
\item A \emph{ring isomorphism} (\texttt{RingIso R S}) consists of a homomorphism $f : R \to S$ with a two-sided inverse function $g : S \to R$. The inverse automatically forms a ring homomorphism (\texttt{RingIso.invHom}), giving \texttt{refl}, \texttt{symm}, \texttt{trans}, and a noncomputable constructor \texttt{ofBijective} from any bijective homomorphism.
\end{itemize}
\end{definition}

\begin{proposition}[Maximal Implies Prime, Direct Proof]
Every maximal ideal $I$ in a commutative ring $R$ is prime (\texttt{Ideal.maximal\_imp\_prime}).
\end{proposition}
\begin{proof}
Suppose $ab \in I$ and $a \notin I$. Since $I \subsetneq I + (a)$ and $I$ is maximal, $I + (a) = \top$, so $1 = i + ra$ for some $i \in I$ and $r \in R$. Multiplying by $b$ yields $b = ib + r(ab) \in I$.
\end{proof}

\section{Quotient Rings, Isomorphism Theorems, and Correspondence}

Given an ideal $I$ of $R$, the relation $a \sim_I b \iff a - b \in I$ defines a \texttt{Setoid R} (\texttt{quotientSetoid I}). We define the quotient ring as
\[
R/I := \mathsf{Quotient}(\texttt{quotientSetoid}\; I) \qquad (\texttt{QuotientRing R I}).
\]
The ring operations lift via \texttt{Quotient.lift} and \texttt{Quotient.lift}$_2$ using the identities $(a_1+b_1)-(a_2+b_2)=(a_1-a_2)+(b_1-b_2)$ and $a_1 b_1 - a_2 b_2 = (a_1-a_2)b_1 + a_2(b_1-b_2)$, giving a verified \texttt{CommRing} instance (\texttt{QuotientRing.instCommRing}) and canonical surjective homomorphism $\pi_I : R \to R/I$ (\texttt{QuotientRing.mkHom}) with $\ker(\pi_I) = I$ (\texttt{QuotientRing.ker\_mkHom}).

\begin{theorem}[Universal Property of Quotients]
For any ring homomorphism $f : R \to S$ vanishing on $I$, there exists a unique ring homomorphism $\bar{f} : R/I \to S$ (\texttt{QuotientRing.liftHom}) satisfying $\bar{f}(\pi_I(a)) = f(a)$ for all $a \in R$ (\texttt{QuotientRing.liftHom\_unique}).
\end{theorem}

Applying the universal property and \texttt{RingIso.ofBijective}, we formalize all three classical Ring Isomorphism Theorems and the Correspondence Theorem:

\begin{theorem}[Ring Isomorphism Theorems]
Let $R, S$ be commutative rings.
\begin{enumerate}
\item \textbf{First Isomorphism Theorem} (\texttt{first\_isomorphism\_theorem}): For any ring homomorphism $f : R \to S$, $R / \ker(f) \cong \mathrm{im}(f)$.
\item \textbf{Second Isomorphism Theorem} (\texttt{second\_isomorphism\_theorem}): For any subring $S \subseteq R$ and ideal $I \subseteq R$, $S + I$ is a subring (\texttt{S\_plus\_I}), $S \cap I$ and $I$ restrict to ideals of $S$ and $S+I$ respectively (\texttt{idealInSubring}), and
\[
S / (S \cap I) \cong (S + I) / I.
\]
\item \textbf{Third Isomorphism Theorem} (\texttt{third\_isomorphism\_theorem}): For ideals $I \le J$ of $R$, letting $J/I := \pi_I(J)$ (\texttt{Ideal.mapSurj}),
\[
(R / I) / (J / I) \cong R / J.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Correspondence Theorem]
For any ideal $I$ of $R$, the maps $J \mapsto \pi_I(J)$ (\texttt{Ideal.mapSurj}) and $K \mapsto \pi_I^{-1}(K)$ (\texttt{Ideal.comap}) form mutually inverse, inclusion-preserving bijections between $\{J \in \mathrm{Ideal}(R) : I \le J\}$ and $\mathrm{Ideal}(R/I)$, preserving both primality and maximality (\texttt{correspondence\_theorem}).
\end{theorem}

Remarkably, \texttt{correspondence\_theorem} uses only \texttt{propext} and \texttt{Quot.sound}, without invoking \texttt{Classical.choice}.

\section{Prime and Maximal Ideal Characterizations}

\begin{theorem}[Quotient Characterizations of Prime and Maximal Ideals]
Let $I$ be an ideal of a commutative ring $R$.
\begin{enumerate}
\item $R/I$ is an integral domain (\texttt{IsIntegralDomain (QuotientRing R I)}) if and only if $I$ is prime (\texttt{quotient\_domain\_iff\_prime}).
\item $R/I$ is a field (\texttt{IsField (QuotientRing R I)}) if and only if $I$ is maximal (\texttt{quotient\_field\_iff\_maximal}).
\end{enumerate}
\end{theorem}
\begin{proof}
In both equivalences, $I \neq \top$ corresponds directly to $[1] \neq [0]$ in $R/I$. For (1), $[a][b] = [0] \iff ab \in I$ translates zero-divisor freeness directly into primality, using no choice. For (2), if $R/I$ is a field and $I \subsetneq J$, picking $a \in J \setminus I$ gives an inverse class $[b]$ with $ab - 1 \in I \subseteq J$, so $1 \in J$ and $J = \top$. Conversely, if $I$ is maximal and $[a] \neq [0]$, then $a \notin I$ forces $I + (a) = \top$, yielding $i \in I$ and $r \in R$ with $i + ra = 1$, hence $[a][r] = [1]$.
\end{proof}

Combining the two characterizations with \texttt{isField\_imp\_isIntegralDomain} yields a second proof that every maximal ideal is prime (\texttt{maximal\_imp\_prime\_via\_quotient}).

\section{The Euclidean--PID--UFD Hierarchy}

We define divisibility $a \mid b$ (\texttt{Dvd}), units (\texttt{IsUnit}), association $a \sim b \iff a \mid b \land b \mid a$ (\texttt{Associated}), irreducible elements (\texttt{IsIrreducible}), and prime elements (\texttt{IsPrimeElem}). We establish the ideal-theoretic dictionary: $a \mid b \iff (b) \le (a)$ (\texttt{dvd\_iff\_principal\_le}), $a \sim b \iff (a) = (b)$ (\texttt{associated\_iff\_principal\_eq}), $(a) = \top \iff \mathrm{IsUnit}(a)$ (\texttt{principal\_eq\_top\_iff\_isUnit}), and for $p \neq 0$, $(p)$ is prime iff $p$ is a prime element (\texttt{principal\_prime\_iff\_isPrimeElem}).

\begin{definition}[Euclidean Domains, PIDs, and UFDs]
\leavevmode
\begin{itemize}
\item A \emph{Euclidean domain} (\texttt{EuclideanDomain R}) is an integral domain equipped with a norm $\delta : R \to \mathbb{N}$ (\texttt{euclidNorm}) and division/remainder maps such that for all $a, b \in R$ with $b \neq 0$, $a = b \cdot \mathrm{div}(a,b) + \mathrm{mod}(a,b)$ and either $\mathrm{mod}(a,b) = 0$ or $\delta(\mathrm{mod}(a,b)) < \delta(b)$.
\item A \emph{principal ideal domain} (\texttt{PID R}) is an integral domain in which every ideal is principal.
\item An integral domain satisfies \texttt{IsUFD R} if: (i) every nonzero non-unit $a \in R$ is associated to the product (\texttt{listProd}) of a list of irreducible elements, and (ii) whenever two lists $fs, gs$ of irreducibles have associated products, $fs$ and $gs$ are permutations of one another up to elementwise association (\texttt{AssocPerm fs gs}).
\end{itemize}
\end{definition}

\begin{theorem}[Euclidean Domain $\Rightarrow$ PID]
Every Euclidean domain is a PID (\texttt{euclidean\_is\_pid}).
\end{theorem}
\begin{proof}
If $I = \bot$, then $I = (0)$. Otherwise, by well-ordering on $\mathbb{N}$ (proved via \texttt{Nat.strongRecOn} in \texttt{nat\_exists\_min}), pick a nonzero $d \in I$ minimizing $\delta(d)$. For any $a \in I$, write $a = dq + r$ with $r = \mathrm{mod}(a,d)$. Then $r = a - dq \in I$. If $r \neq 0$, then $\delta(r) < \delta(d)$, contradicting minimality; hence $r = 0$ and $a \in (d)$.
\end{proof}

\begin{lemma}[Divisibility and Primality in Domains and PIDs]
\leavevmode
\begin{enumerate}
\item In any integral domain, every prime element is irreducible (\texttt{domain\_prime\_imp\_irreducible}, using only \texttt{propext}).
\item In any PID, every irreducible element $p$ generates a maximal ideal (\texttt{pid\_irreducible\_principal\_maximal}).
\item In any PID, an element is irreducible if and only if it is prime (\texttt{pid\_irreducible\_iff\_prime}).
\item \textbf{ACCP} (\texttt{pid\_accp}): Every ascending chain of ideals $I_0 \le I_1 \le \cdots$ in a PID stabilizes: there exists $N \in \mathbb{N}$ such that $I_n = I_N$ for all $n \ge N$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (2), if $(p) \le (c)$ then $p = ck$, so either $c$ is a unit (making $(c) = \top$) or $k$ is a unit (making $c \sim p$ and $(c) = (p)$). Part (3) combines (1), (2), \texttt{Ideal.maximal\_imp\_prime}, and \texttt{principal\_prime\_iff\_isPrimeElem}. For (4), the union $U = \bigcup_n I_n$ is an ideal, hence principal $U = (d)$; choosing $N$ with $d \in I_N$ gives $I_n \subseteq U = (d) \subseteq I_N \subseteq I_n$ for all $n \ge N$.
\end{proof}

\begin{theorem}[Uniqueness of Prime Factorizations]
In any integral domain, if $fs$ consists of prime elements, $gs$ consists of irreducible elements, and $\mathrm{listProd}(fs) \sim \mathrm{listProd}(gs)$, then $\mathrm{AssocPerm}(fs, gs)$ (\texttt{ufd\_unique\_factorization}).
\end{theorem}
\begin{proof}
Proceed by induction on $fs$, using only \texttt{propext}. If $fs = []$, then $\mathrm{listProd}(gs)$ is a unit, so $gs = []$ since irreducibles are non-units. If $fs = p :: fs'$, primality of $p$ yields some $q \in gs$ with $p \mid q$ (\texttt{prime\_dvd\_listProd}). Splitting $gs = l_1 ++ [q] ++ l_2$, irreducibility of $q$ and non-unitness of $p$ force $p \sim q$, say $q = pc$ for a unit $c$. Canceling $p$ in the integral domain and absorbing the unit $c$ gives $\mathrm{listProd}(fs') \sim \mathrm{listProd}(l_1 ++ l_2)$. Applying the induction hypothesis and inserting $(p,q)$ yields $\mathrm{AssocPerm}(fs, gs)$.
\end{proof}

\begin{theorem}[PID $\Rightarrow$ UFD]
Every PID is a unique factorization domain (\texttt{pid\_is\_ufd}).
\end{theorem}
\begin{proof}
For existence, suppose toward a contradiction that some nonzero non-unit $a$ admits no factorization into irreducibles (call such elements \emph{bad}). Any bad element $x$ cannot be irreducible, so $x = bc$ with neither $b$ nor $c$ a unit. If neither $b$ nor $c$ were bad, concatenating their factorizations would factor $x$. Hence at least one proper divisor $y \in \{b, c\}$ is bad, with $y \mid x$ and $x \nmid y$. Iterating this choice via \texttt{Classical.choose} constructs a strictly ascending chain of principal ideals $(x_0) \subsetneq (x_1) \subsetneq \cdots$, contradicting \texttt{pid\_accp}. Uniqueness follows immediately from \texttt{pid\_irreducible\_iff\_prime} and \texttt{ufd\_unique\_factorization}.
\end{proof}

\section{Concrete Instantiation for \texorpdfstring{$\mathbb{Z}$}{Z}}

We instantiate \texttt{CommRing Int} (\texttt{instCommRingInt}), \texttt{IntegralDomain Int} (\texttt{instIntegralDomainInt}), and \texttt{EuclideanDomain Int} (\texttt{instEuclideanDomainInt}) using \texttt{euclidNorm := Int.natAbs}, Euclidean division \texttt{(/)} and remainder \texttt{(\%)}, \texttt{Int.mul\_ediv\_add\_emod}, \texttt{Int.emod\_nonneg}, and \texttt{Int.emod\_lt}. Applying the general hierarchy theorems immediately yields:
\begin{itemize}
\item \texttt{instPIDInt : PID Int := euclidean\_is\_pid Int},
\item \texttt{int\_is\_ufd : IsUFD Int := pid\_is\_ufd}.
\end{itemize}

\section{Verification and Axiom Audit}

Running \texttt{lean RingTheory.lean} under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit\\ \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) exits with status~0, zero errors, and zero warnings. Static inspection confirms zero occurrences of \texttt{sorry}, \texttt{axiom}, \texttt{native\_decide}, or external imports. Table~\ref{tab:axioms} summarizes the verbatim \texttt{\#print axioms} output recorded in \texttt{anc/verification.log}.

\begin{table}[h]
\centering
\caption{Axiom dependencies of all 21 audited declarations in \texttt{RingTheory.lean} (namespace \texttt{RingTheory}), matching \texttt{anc/verification.log}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Axioms \\
\midrule
\texttt{domain\_prime\_imp\_irreducible} & \texttt{propext} \\
\texttt{ufd\_unique\_factorization} & \texttt{propext} \\
\midrule
\texttt{RingHom.ker\_eq\_bot\_iff\_injective} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{QuotientRing.instCommRing} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{QuotientRing.ker\_mkHom} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{QuotientRing.liftHom\_unique} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{correspondence\_theorem} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{quotient\_domain\_iff\_prime} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{pid\_irreducible\_principal\_maximal} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{pid\_accp} & \texttt{propext}, \texttt{Quot.sound} \\
\midrule
\texttt{field\_is\_integralDomain} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{Ideal.maximal\_imp\_prime} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{first\_isomorphism\_theorem} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{second\_isomorphism\_theorem} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{third\_isomorphism\_theorem} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{quotient\_field\_iff\_maximal} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{maximal\_imp\_prime\_via\_quotient} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{euclidean\_is\_pid} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{pid\_irreducible\_iff\_prime} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{pid\_is\_ufd} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{int\_is\_ufd} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Contribution and Verification Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{RingTheory.lean}) were generated with AI assistance (Google Gemini via Antigravity) under the contribution of Jaden Wong, with no human author claimed (\texttt{authorshipMode: no-human-author-claimed}, \texttt{humanUnderstanding: none}). All formal definitions, proofs, and theorem statements were mechanically verified against the Lean~4.37.1 kernel with zero errors, zero warnings, zero \texttt{sorry}s, and zero custom axioms, as recorded in \texttt{anc/verification.log}.

\end{document}